\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=25mm,top=26mm,bottom=26mm,headheight=14pt,headsep=5mm,footskip=11mm]{geometry}
\usepackage{enumitem,needspace,xcolor,fancyhdr}
\definecolor{ink}{HTML}{1D4655}
\usepackage[colorlinks=true,allcolors=ink,linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Small principal ideals in real quadratic fields of prime discriminant},
  pdfauthor={Qian Feng},pdflang={en}}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[3]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\operatorname{N}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\I}{\mathfrak a}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\title{Small principal ideals in real quadratic fields\\of prime discriminant}
\author{Qian Feng}
\date{\normalsize 17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We count primitive principal ideals in a short segment of the unit
period as the discriminant varies over primes. At norm scale
$\sqrt p/\log p$ the normalized positions and norms have a Poisson
limit of intensity $12/\pi^2$. At smaller scales we give the
probability of finding at least $k$ ideals, including a transition
formula when the available length after $k$ large partial quotients
stays bounded. The proof counts the intervening continued fraction
words by their denominators. It also gives the asymptotic maximum
multiplicity for any growing subpower reduction of the norm cutoff.
\end{abstract}

\section{A segment of the unit period}
Choose $p$ uniformly among primes $X<p\le2X$ with $p\equiv1\bmod4$.
Write $H=\log X$, $K_p=\Q(\sqrt p)$ and $R_p=\log\epsilon_p$,
where $\epsilon_p>1$ generates the units modulo signs.
An integral ideal is primitive if no $(d)$ with integer $d>1$
divides it. For a nonzero principal ideal $\I=(\beta)$ define
\[
 t_p(\I)=\tfrac12\log|\beta/\bar\beta|\pmod {R_p},
 \quad 0\le t_p(\I)<R_p,\qquad
 s_p(\I)=\frac{t_p(\I)}{\log p}-\frac14 .
\]
Here the bar denotes conjugation. Write $\N\I$ for the absolute ideal
norm. Fix $0<b<1/20$. The segment $0<s_p\le b$ lies inside one period
for large $p$, since $\sqrt p\le|\epsilon_p-\bar\epsilon_p|\le2\epsilon_p$.
Throughout we count only primitive principal ideals. Put
\[
 M_p(T)=\#\{\I:0<s_p(\I)\le b,\ \N\I\le\sqrt p/T\},
 \qquad C=12/\pi^2 .
\]

\begin{theorem}[Local Poisson law]\label{poisson}
The counts of the points
$\big(s_p(\I),(\N\I)\log p/\sqrt p\big)$ in any finite collection
of disjoint bounded half-open rectangles in $(0,b]\times(0,\infty)$
converge jointly to independent Poisson variables with means $C$
times the respective areas. In particular, for $\lambda>0$,
$M_p(H/\lambda)$ converges in law to $\operatorname{Pois}(Cb\lambda)$.
\end{theorem}

For example, the probability that this segment contains no such
ideal of norm at most $\lambda\sqrt p/\log p$ tends to
$\exp(-Cb\lambda)$. At smaller norm cutoffs a spacing constraint
becomes important. The first ideal needs a distance of at least
$\tfrac12\log T-O(1)$ from the left endpoint and each subsequent
gap is at least $\log T-O(1)$. In the next result $\log Y$ measures
the remaining length.

\begin{theorem}[Rare events]\label{rare}
Let $k\ge1$ be fixed, $T/H\to\infty$ and
$Y=X^b/T^{k-1/2}$.
\begin{enumerate}
\item If $Y\to\infty$, then
\[
 \PP(M_p(T)\ge k)\sim\frac1{k!}
       \left(\frac{C\log Y}{T}\right)^k .
\]
\item If $Y\to y\in(0,\infty)$, then
\begin{equation}\label{critical}
 T^k\PP(M_p(T)\ge k)\longrightarrow
 \int_1^2\ \sum_{d_1,\ldots,d_k\ge1}
 \left(\prod_{i=1}^k\frac{2\varphi(d_i)}{d_i^2}\right)
 F_k\left(\frac{yx^b}{d_1\cdots d_k}\right)\dd x ,
\end{equation}
where $\varphi$ is Euler's totient and
\[
 F_k(v)=\int_{\substack{u_i\ge1\\u_1\cdots u_{k-1}\sqrt{u_k}\le v}}
                \prod_{i=1}^k\frac{du_i}{u_i^2}.
\]
The sum is finite since $F_k(v)=0$ for $v\le1$.
\item If $\limsup Y<2^{-b}$, the event is eventually impossible.
\end{enumerate}
\end{theorem}

For example, at $T=X^{b/(k-1/2)}$ only $d_1=\cdots=d_k=1$
contributes. For $k=1$, $F_1(v)=1-v^{-2}$ for $v\ge1$, giving
$T\PP(M_p(T)\ge1)\to 2\int_1^2(1-x^{-2b})\dd x$ at $T=X^{2b}$.
The first part also covers $\log Y\to\infty$ arbitrarily slowly.

\begin{theorem}[Growing multiplicity]\label{large}
Let $T\to\infty$ with $\log T=o(H)$.
For $0<\delta<b$ and integers $k\ge1$ with $kT\ge H$ and
$k\log T\le (b-\delta)H$,
\[
 \log\PP(M_p(T)\ge k)=-k\log(kT/H)+O_{b,\delta}(k).
\]
Consequently $\max_p M_p(T)\sim bH/\log T$ in this sample.
For $0<\alpha<b$, the number of sampled primes with
$M_p(T)\ge\lceil\alpha H/\log T\rceil$ is $X^{1-\alpha+o(1)}$.
\end{theorem}

\paragraph{Context.}
Kala and Tinkov\'a \cite{KT} discuss small primitive principal
ideals in quadratic families with prescribed continued fraction
periods. Kala and Miska \cite{KM} study partial quotients in the
periods of $\sqrt p$ and $\sqrt{2p}$. Poisson limits for large
digits under the Gauss measure are classical, see \cite{GKR}.
Here we vary the prime discriminant and impose a position cutoff
on the ideal. In particular, the denominators of the words between
large digits remain visible in \eqref{critical}. The short segment
does not determine the full regulator. The results leave open
whether infinitely many real quadratic fields have class number one.

\section{From primes to continued fractions}
Write $z_p=\{(\sqrt p-1)/2\}$, with braces denoting fractional part.
We first record the accuracy of the replacement of $z_p$ by a
uniform variable. All estimates below are unconditional.

\begin{lemma}\label{primes}
For a fixed interval $J\subset[1,2]$ of positive length,
conditional on $p/X\in J$, the discrepancy of $z_p$ over intervals
in $[0,1]$ is at most $X^{-1/10+o(1)}$.
\end{lemma}
\begin{proof}
Write $e(t)=\exp(2\pi it)$. For $1\le h\le X^{1/10}$ put
$F=h\sqrt X$. We bound the sum of $\Lambda(n)e(h\sqrt n/2)$
over $X<n\le W$, $n\equiv1\bmod4$, uniformly for $W\le2X$.
Use Vaughan's identity and the second derivative test \cite{IK}.
With $U=X^{1/4}$ and subscripts indicating truncation,
\[
 \Lambda=\Lambda_{\le U}+\mu_{\le U}*\log
 -\mu_{\le U}*\Lambda_{\le U}*1+(\mu_{>U}*1)*\Lambda_{>U}.
\]
The first term vanishes here. In the next two the outer variable
$d$ is at most $U^2$. The inner second derivative has size
$\asymp F/(X/d)^2$ on the required residue class. With partial
summation for the logarithm, the contribution is
\[
 \ll X^{o(1)}\sum_{d\le U^2}
 \left(\sqrt F+\frac{X}{d\sqrt F}\right)\ll X^{4/5+o(1)}.
\]
Split the last convolution into residue classes and dyadic blocks
$m\asymp M$, $n\asymp N$, $MN\asymp X$, $M\ge N\gg U$
after interchanging variables if needed. Coefficients are $X^{o(1)}$.
Apply Cauchy--Schwarz in $m$ and expand the inner square.
For $d=|n_1-n_2|>0$ the phase difference has second derivative
of size $\asymp Fd/(NM^2)$ on the common interval in $m$.
Thus each block sum $S$ satisfies
\begin{align*}
 |S|^2&\ll X^{o(1)}M\left(MN+N\sum_{1\le d\ll N}
       \left(\sqrt{Fd/N}+M\sqrt{N/(Fd)}\right)\right)\\
 &\ll X^{2+o(1)}(N^{-1}+\sqrt F/M+F^{-1/2})\ll X^{9/5+o(1)}.
\end{align*}
Removing prime powers of exponent at least two and using partial
summation gives prime sums $\ll X^{9/10+o(1)}$. The shift by
$-1/2$ only changes a phase. Apply the prime number theorem in
progressions and Erd\H{o}s--Tur\'an \cite{KN} with cutoff
$\lfloor X^{1/10}\rfloor$.
\end{proof}

\paragraph{The ideal attached to a convergent.}
Put $f_p=\lfloor(\sqrt p-1)/2\rfloor$. For integers $m,q$ with $q\ge1$ set
\[
 \beta=m+qf_p+q(1+\sqrt p)/2,\qquad
 r=\bar\beta=m-qz_p,\qquad \beta=q\sqrt p+r .
\]
Primitivity is exactly $(m,q)=1$ by the integral basis. Conversely
each counted ideal has a unique generator positive at the chosen
embedding with logarithm in $[0,R_p)$. For this generator,
$|r/\beta|\le p^{-1/2}$, so $q=(\beta-r)/\sqrt p$ is positive and
\[
 q|r|=\frac{\N\I}{\sqrt p}(1-r/\beta),\qquad
 q\le(1+p^{-1/2})p^b\sqrt{\N\I/\sqrt p}.
\]
When $\N\I=o(\sqrt p)$, Legendre's criterion makes $m/q$ a
convergent of $z_p$.

Write $z=[0;A_1,A_2,\ldots]$, with convergents $m_j/q_j$
starting at $0/1$, and $q_{-1}=0$. For the digit $a=A_{j+1}$,
\[
 (q_j|m_j-q_jz|)^{-1}=[a;A_{j+2},\ldots]+q_{j-1}/q_j\in(a,a+2).
\]
For $z=z_p$ and $a\to\infty$, the corresponding generator therefore
has, uniformly, with $t=\tfrac12\log|\beta/\bar\beta|$ before reduction,
\begin{equation}\label{position}
 \frac{\N(\beta)}{\sqrt p}=\frac{1+O(1/a+p^{-1/2})}{a},
 \qquad
 \exp(t-\tfrac14\log p)=q_j\sqrt a\,(1+O(1/a+p^{-1/2})).
\end{equation}
Here $\N(\beta)=|\beta\bar\beta|$. The second formula follows by
squaring and using $\beta=q_j\sqrt p+r$. If its right side lies
strictly above $1$ and at most $p^b$, the generator lies in our
segment. Distinct such convergents give distinct ideals by uniqueness.

\section{Counting the intervening words}
A finite word $W$ of positive integers has continuant $Q(W)$,
the denominator of $[0;W]$, with $Q(\varnothing)=1$. For each
$d\ge1$ there are exactly $2\varphi(d)$ words with $Q(W)=d$.
For $d>1$ use the two expansions of each reduced fraction in
$(0,1)$ of denominator $d$. For $d=1$ the words are empty or $(1)$.
Put $w(d)=2\varphi(d)/d^2$. The identity
$\varphi(d)/d=\sum_{h\mid d}\mu(h)/h$ gives
\begin{equation}\label{mass}
 \sum_{d\le D}w(d)=C\log D+O(1),\qquad
 \sum_{d_1\cdots d_k\le D}\prod_i w(d_i)
 \sim \frac{(C\log D)^k}{k!}\quad(D\to\infty)
\end{equation}
for fixed $k$. Indeed $2/\zeta(2)=C$, and the second formula
follows by rescaling $\log d_i$ by $\log D$ and integrating
over the unit simplex. The same argument works on any fixed
bounded region with boundary of measure zero in the positive orthant.

Mark $k$ digits in increasing order, with prefix
\[
 W_1,a_1,W_2,a_2,\ldots,W_k,a_k,\qquad
 d_i=Q(W_i),\quad D_i=d_1\cdots d_i .
\]
The intervening words are unrestricted and may contain further
large digits. Each choice of marked indices determines a unique
such decomposition. Write $Q_i^-$ and $Q_i^+$ for the denominators
immediately before and after $a_i$. If $a_i\ge cT$ for fixed $c>0$,
the recurrence for denominators gives
\begin{equation}\label{mult}
 D_i\prod_{l<i}a_l\le Q_i^-
 \le D_i(1+1/(cT))^{2k}\prod_{l<i}a_l,\qquad
 1\le Q_i^+/(a_i Q_i^-)\le1+1/(cT).
\end{equation}
Indeed, adjoining $W$ to a prefix with current and previous
denominators $q,q'$ gives $qQ(W)+q'Q(W')$, where $W'$ drops
the first digit of $W$ and the second term vanishes for the empty
word. We have $Q(W')\le Q(W)$, and just after a marked digit
$q'/q\le1/(cT)$.

\begin{lemma}[Weight of a marked prefix]\label{box}
Fix $k$, $c>0$ and intervals $I_i\subset[c,\infty)$ of
positive length, possibly unbounded. Let $T\to\infty$. For words $W_i$ restrict
$a_i/T\in I_i$. Suppose for all choices of the first $k-1$ digits
in their ranges that $Q_k^-\sqrt T\ll X^b$.
The probability of this prefix condition for $z_p$, also
conditional on $p/X\in J$ as in Lemma~\ref{primes}, is
\[
 (1+o(1))\frac{1}{T^kD_k^2}
            \prod_{i=1}^k\int_{I_i}\frac{du}{u^2},
\]
uniformly over the words with the stated bound.
\end{lemma}
\begin{proof}
The interval of numbers starting with a given prefix of current and
previous denominators $q,q'$ has length $1/(q(q+q'))$, by the
determinant formula for consecutive convergents. Here this gives
$(1+O_{k,c}(1/T))D_k^{-2}\prod_i a_i^{-2}$ by \eqref{mult}.
For fixed earlier digits, consecutive choices of the last digit
form one interval of length $\asymp_{I_k}1/(T(Q_k^-)^2)\gg X^{-2b}$.
Since $2b<1/10$, Lemma~\ref{primes} gives relative error $o(1)$
on each such interval. Summing, and using
$T\sum_{a/T\in I_i}a^{-2}\to\int_{I_i}du/u^2$, proves the claim.
\end{proof}

We will also need an upper bound with a restriction on the
earlier digits. For fixed $k$, $a_i\ge cT$, $D_k\le L$, and
$Q_k^-\sqrt T\le C_0X^b$, the expected number of markings is
\begin{equation}\label{crude}
 \ll_{k,c,C_0} T^{-k}(1+\log L)^k\qquad(L\ge1).
\end{equation}
If some $a_i>AT$ with fixed $A>1+c$, the upper limiting ratio
to the displayed bound is $O_{k,c,C_0}(1/A)$. Indeed, first
transfer the last digit interval for each admissible prefix
as above, taking its lower endpoint to be $AT$ when required.
Then drop the restriction on $Q_k^-$ in the Lebesgue sum.
Use \eqref{mass} and $\sum_{a>AT}a^{-2}\ll1/(AT)$.
The order of these steps matters when the expected count is small.

\section{Fixed multiplicities}
\begin{proof}[Proof of Theorem~\ref{poisson}]
Use $T=H$ and label the $k$ slots in a mixed factorial moment
of the rectangle counts. A contributing ordered choice of distinct
ideals can be sorted by convergent index, giving one of $k!$
permutations of the labels. For each such order, all $a_i\ge cH$
for some fixed $c>0$ by the bounded norm coordinate. Also
$Q_k^-\sqrt H\ll X^b$ and $D_k\ll X^b$. By \eqref{crude} the
contribution with some $a_i>AH$ is $O_k(1/A)$ in the limit,
with constants allowed to depend on the rectangles.

For the rest put $u_i=a_i/H$ and $v_i=\log d_i/H$. Uniformly
on $c\le u_i\le A$, \eqref{position} and \eqref{mult} give
\[
 s_i=v_1+\cdots+v_i+o(1),\qquad
 \frac{\N\I_i\log p}{\sqrt p}=1/u_i+o(1).
\]
Here positions are computed before reduction. All words in the
approximating region $\sum_i v_i\le b+\eps$ satisfy
$Q_k^-\sqrt H\ll X^{b+2\eps}$, so Lemma~\ref{box} applies with
$b+2\eps<1/20$ in place of $b$. By that lemma and \eqref{mass},
the limiting measure for the ordered list is
\[
 C^k\prod_i dv_i\,du_i/u_i^2 .
\]
Indeed this holds first on boxes, then by inner and outer box
approximation on the region in question, whose boundary has
measure zero. The factors $H^k$ from \eqref{mass} cancel $H^{-k}$
in Lemma~\ref{box}. The change of variables to cumulative positions
and reciprocal marks gives constant density $C^k$ on the ordered
region. Let $A\to\infty$. Summing over permutations covers the
product of the labelled rectangles exactly once up to null sets.
These are the mixed factorial moments of the asserted independent
Poisson laws, which determine the distribution. The last assertion
follows by squeezing the norm threshold since $\log p/H\to1$
uniformly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rare}]
Write $x=p/X$ and $u_i=a_i/T$. For a counted $k$-tuple sorted
by index, \eqref{position} gives $u_i\ge1-o(1)$ and
$Q_k^-\sqrt T\ll X^b$. Applying \eqref{mult} at the last digit gives
\begin{equation}\label{cut}
 D_k u_1\cdots u_{k-1}\sqrt{u_k}\le (1+o(1))Yx^b .
\end{equation}
This proves part 3. On any fixed compact range of positive $u_i$,
the conditions $u_i\ge1$ and \eqref{cut} with factor $1$ suffice
away from their boundaries. In fact \eqref{position} puts every
position above the lower endpoint, and the ratios of consecutive
values of $Q_i^-\sqrt{a_i}$ are $\gg T$ in increasing order.

Suppose $Y\to\infty$. Consider $\E\binom{M_p(T)}k$, which counts
increasing choices. By \eqref{cut}, $D_k\le 3Y$ for large $X$.
The contribution of some $u_i>A$ is
$O_k(A^{-1}(\log Y/T)^k)$ in upper limit by \eqref{crude}.
For fixed $A>2$ and $0<\eta<1/2$ bound the remaining choices
above and below by the respective conditions
\[
 \begin{array}{lll}
  D_k\le3Y, &1-\eta\le u_i\le A &\text{(upper)},\\
  D_k\le Y/(2A^k), &1+\eta\le u_i\le A &\text{(lower)} .
 \end{array}
\]
Both satisfy the hypothesis on $Q_k^-$ in Lemma~\ref{box}.
For each bound, summing over the words and using \eqref{mass}
gives an asymptotic
\[
 \frac1{k!}\left(\frac{C\log Y}{T}
                \int_{1\mp\eta}^A\frac{du}{u^2}\right)^k .
\]
Letting $\eta\downarrow0$ and $A\to\infty$ proves the desired
asymptotic for the binomial moment. For $k+1$ choices,
\eqref{cut} gives $D_{k+1}\le3Y/T$ if any exist.
Thus \eqref{crude} bounds their moment by
$O_k(((1+\log Y)/T)^{k+1})$, negligible since $\log Y\le bH$
and $H=o(T)$. Use
$0\le\binom nk-\ind_{n\ge k}\le(k+1)\binom n{k+1}$
to obtain part 1.

If $Y\to y\in(0,\infty)$, \eqref{cut} leaves finitely many words
and confines all $u_i$ to a fixed compact subset of $(0,\infty)$.
There cannot be $k+1$ ideals. For each tuple of words apply
Lemma~\ref{box} on boxes in the $u_i$ and on subintervals of $x$.
The prime number theorem gives Lebesgue measure in $x$.
After multiplying by $T^k$, the limiting measure is
$D_k^{-2}\,dx\prod_i du_i/u_i^2$. The boundaries $u_i=1$ and
equality in the limiting form of \eqref{cut} have measure zero.
Box approximation and the $2\varphi(d_i)$ choices per word
give \eqref{critical}.
\end{proof}

\section{Many ideals in one segment}
\begin{proof}[Proof of Theorem~\ref{large}]
First, the determinant of the integral basis coordinates of two
distinct primitive generators $\beta,\gamma$ in the segment is
nonzero. For $d=|t_p((\beta))-t_p((\gamma))|$ it follows that
\[
 \sqrt p\le|\beta\bar\gamma-\bar\beta\gamma|
       \le 2\sqrt{\N(\beta)\N(\gamma)}\,e^d
       \le 2\sqrt p\,e^d/T .
\]
Hence $M_p(T)\le1+b\log p/\log(T/2)$ for $T>2$.

For the probability upper bound there are at most $C_1 H$
possible digit positions by the Fibonacci lower bound on
denominators. Each selected digit must be at least $T/2$, and
$Q_k^-\sqrt T\le3X^b$. For each fixed list of positions, transfer
the event with these relaxed requirements to Lebesgue measure.
Indeed after fixing the prefix through the digit before the last
selection, the last tail interval has length $\gg X^{-2b}$.
The relative error is uniform even for growing $k$. Under Lebesgue
measure the conditional density of the remaining continued fraction
after a prefix with denominators $q,q'$ is
$(1+v)/(1+vz)^2$, $v=q'/q$, by the fractional linear inverse.
It lies between $1/2$ and $2$. Each selected digit therefore costs
a factor $\ll1/T$ in probability. Dropping the denominator
constraint after transfer gives
\[
 \PP(M_p(T)\ge k)\le (1+o(1))
 \binom{\lceil C_1 H\rceil}k(C_2/T)^k\le(C_3H/(kT))^k .
\]

For the lower bound take $n=\lfloor c_\delta H\rfloor$ with
$c_\delta>0$ small. Eventually $k\le n$, since $k/H\to0$.
At any $k$ of the first $n$ positions require digits in $[4T,8T]$
and at the others require digits $<T/2$. Also impose
$q_n\le X^{b-\delta/2}$. For each pattern the Lebesgue probability
is at least
\[
 \tfrac12(c_4/T)^k\exp(-C_5 n/T).
\]
To see this, generate digits successively from their Lebesgue
conditional laws renormalized on the required ranges.
At each step the retained mass is at least $c_4/T$ or $1-C_6/T$,
respectively, by the density bounds. At an unselected step the
conditional expectation of $\log(A_i+1)$ is bounded absolutely,
since digit $a$ has probability $O(a^{-2})$ under this sampling.
Choose $c_\delta$ small enough that with probability at least
$1/2$ their sum is at most $\delta H/4$, by Markov's inequality.
The other positions contribute at most
$k\log(8T+1)\le(b-3\delta/4)H$ eventually. Use
$q_n\le\prod_{i\le n}(A_i+1)$ and multiply back the retained masses.

Each resulting cylinder has length at least
$\tfrac12 X^{-2b+\delta}$, so the union transfers with relative
error $o(1)$. Equation \eqref{position} puts all selected ideals
in the segment since $\sqrt{8T}=X^{o(1)}$, and gives their norm
bound. The patterns are disjoint. Since $H/T\le k$, this yields
\[
 \PP(M_p(T)\ge k)\gg\binom nk(c_4/T)^k\exp(-C_5n/T)
             \ge(c_\delta' H/(kT))^k .
\]
This proves the logarithmic estimate. For
$k=\lceil\alpha H/\log T\rceil$ one has $k\log(kT/H)=\alpha H+o(H)$.
The prime number theorem gives the asserted count. Let $\alpha$
increase to $b$ and apply the determinant bound for the maximum.
\end{proof}

\paragraph{Scope of the limit law.}
The estimates concern a segment of logarithmic length \(b\log p\).
For a prime discriminant, genus theory gives odd ordinary class number
\(h_p\), so the class number formula yields
\[
 h_p=1 \quad\Longleftrightarrow\quad R_p>\sqrt p\,L(1,\chi_p)/6,
 \qquad \chi_p(n)=(p/n).
\]
Here the symbol is Kronecker's. A count inside the specified segment
does not determine the full period \(R_p\).

\end{document}